\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[left=29mm,right=29mm,top=26mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr,hyperref}
\definecolor{ink}{RGB}{19,54,79}
\definecolor{sea}{RGB}{12,99,101}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdfauthor={Ke Yu},pdftitle={Admissible tuples from equal moments and complementary divisors}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\rho^*}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\color{ink}\bfseries Admissible tuples from equal moments\\[3pt]
and complementary divisors\par}
\medskip
{\large Ke Yu}\par
\smallskip
{\small\href{https://orcid.org/0009-0005-8320-6534}{ORCID 0009-0005-8320-6534}
\enspace $\cdot$ \enspace 22 December 2026}
\end{center}
\begin{abstract}
We bound the least diameter of an admissible $k$-tuple from above
by $k\log k$ times one minus an explicit saving. Writing $\log_j$
for the $j$-fold iterated natural logarithm, the saving is asymptotic to
\[
 2\log 2\,\frac{(\log_4 k)^{3/2}}{\sqrt{\log_2 k}\,(\log_3 k)^{3/2}} .
\]
We give two further terms in its coefficient and a corresponding
lower bound for the excess of the maximal admissible set size over
the prime counting function. A weighted estimate for cyclotomic
multiplicities produces many sign vectors with equal moments. Their
complementary products let us remove one class modulo each large
integer at small total cost. The main bounds are formalized in Lean~4.
\end{abstract}

\section{The result}
Call a set of integers \emph{admissible} if it misses a residue class
modulo each prime. Write $H(k)$ for the least diameter of an admissible
set of $k$ integers and $\R(x)$ for the largest size of an admissible
subset of $[1,x]$. Use natural logarithms, with $\log_j$ denoting
$j$ iterations. At a large argument $x$ put
\[
 t=\log x,\quad L=\log t,\quad u=\log L,\quad v=\log u,\quad
 w=\log v,\quad \ell=\log 2 .
\]
Set
\[
 g(x)=\frac{v^{3/2}}{\sqrt L\,u^{3/2}},\qquad
 b_c(x)=2\ell\left(1-\frac{w+2+4\ell}{2v}
                      +\frac{c-w^2/8}{v^2}\right).
\]
Write
\[
 \chi_*=\frac{\log(8\ell)-254/100+2\ell+\ell^2}{2}.
\]
\begin{thm}\label{main}
Fix any real $c<\chi_*$. For all sufficiently large integers $k$,
\begin{equation}\label{diam}
 \boxed{H(k)< k\log k\,\big(1-b_c(k)g(k)\big)} .
\end{equation}
A minimizing tuple may be taken with endpoints $0$ and $H(k)$
and mean at most $H(k)/2$. For all sufficiently large real $x$,
\begin{equation}\label{density}
 \R(x)-\pi(x)\ \ge\ \frac{x}{\log x}\,b_c(x)g(x).
\end{equation}
\end{thm}
We have $0.519837<\chi_*<0.519839$. Thus $c=0.519837$
is one explicit choice. The thresholds in the theorem may depend on $c$.

\newpage
\paragraph{Size of the improvement.}
For any fixed real $c$, the coefficient $b_c(x)$ is eventually
positive, nondecreasing and strictly below $2\ell$, with
\begin{equation}\label{profile}
 b_c(x)\longrightarrow 2\ell,\qquad
 \frac{2\ell-b_c(x)}{w/v}\longrightarrow \ell .
\end{equation}
Indeed the limits follow directly from the definition, and the
derivative of $b_c$ with respect to $v$ is
$\ell(w+1+4\ell)/v^2+O_c((1+w^2)/v^3)$. Thus any fixed
$0<b<2\ell$ can replace $b_c$ in the theorem.

Yu~\cite{Yu} obtained a relative saving $bv/(Lu)$ for each fixed
$0<b<\ell$. The present scale is larger even than $u/L$, since
\[
 \frac{g}{v/(Lu)}=\sqrt{\frac{Lv}{u}},\qquad
 \frac{g}{u/L}=\frac{\sqrt L\,v^{3/2}}{u^{5/2}},
\]
and both ratios tend to infinity. The theorem supplies a lower bound
on the saving. It leaves open whether $H(k)\sim k\log k$.

\paragraph{Outline.}
The main difficulty is to omit one class modulo each prime above a
cutoff $Q$ chosen well below the length $N$ of our interval.
Sections~\ref{proj} and~\ref{large} use integer points with small
projections in many directions. This is related to the arithmetic
Kakeya problem studied by Green and Ruzsa~\cite{GR}.
The points come from pairs of complementary divisors of one integer.
We need many such pairs with both factors in short intervals.
An equality of moments makes these intervals short.

Section~\ref{moments} counts moment vectors by exposing their entries
in order. A new entry, after fixing its predecessors, is separated from
the other possible values by an integer divisible by many prime powers.
Section~\ref{gap} proves a quantitative bound for this separation.
It uses a finite graph of squarefree orders, a mean square estimate
for derivatives at roots of unity and time-dependent weights. At each time we split the vertices
by size and use different estimates on the two parts. Finally, Section~\ref{smooth}
treats the primes up to $Q$ by averaging a sieve on smooth
multipliers. Section~\ref{inverse} combines the estimates and
passes from density to diameter.

\paragraph{An example of equal moments.}
The sets $\{0,3\}$ and $\{1,2\}$ agree in size and sum. Their
difference polynomial is $1-X-X^2+X^3=(1-X)(1-X^2)$, so two
Taylor coefficients at $1$ vanish. For $b_i=24(B+i)+1$ the
complementary divisors $b_0b_3,b_1b_2$ satisfy
\[
 b_1b_2-b_0b_3=2\cdot24^2.
\]
The relative difference is $O(B^{-2})$ because the constant
and linear moments agree. We use many simultaneous moment
equalities and choose $B$ large enough to control all the desired
projections at once.

\paragraph{Conventions.}
We use $\pi(x)$ for the number of primes at most $x$. All asymptotic
estimates concern sufficiently large arguments. The notation
$O$, $o$ and $\ll$ refers to the limit under discussion, with fixed
parameters held constant. Throughout we use the classical prime
number theorem in the form $\pi(y)=\operatorname{li}(y)+O(y/\log^4 y)$.
In particular $\pi(y)=y/\log y+O(y/\log^2 y)$.

\newpage

\section{First nonzero Taylor coefficients}\label{gap}
For $A\in\Z[X]$ write $a_j(A)=[Y^j]A(1+Y)$. The problem of
vanishing at $1$ with coefficients in $\{-1,0,1\}$ has a long
history. In particular Borwein and Mossinghoff~\cite{BM} used
cyclotomic divisibility. We estimate simultaneous multiplicities
at different orders. Throughout this section we use the local notation
\[
 K=\log j,\quad r=\log K,\quad \eta=\log(n/j^2).
\]
\begin{lem}\label{spacing}
Let $K/r^2\le n/j^2\le Kr^6$ and suppose that $A$ has degree
below $n$, coefficients in $\{-1,0,1\}$ and a zero of order exactly
$j$ at $1$. Write
\[
 a_0=\eta+2\log r-\log4+3 .
\]
Uniformly as $j\to\infty$ we have
\[
 \log|a_j(A)|\ \ge\ jK-
 \frac{jK}{r-\log a_0-\ell+(146/100+o(1))/r} .
\]
\end{lem}
The denominator is positive for all sufficiently large $j$. In the
proof we fix $0<\eps\le 10^{-5}$, put $a=a_0+\eps$, and prove the
estimate with $\log a$ in place of $\log a_0$ and $146/100$ in place
of $146/100+o(1)$. Since $a_0=r+O(\log r)$ uniformly, this suffices
by taking $\eps$ arbitrarily small. In particular we may assume
$(1-\eps)r\le a\le(1+\eps)r$.

\paragraph{A finite graph.}
Take $A_0=8\log r$ and $B=K-\log r+1$. The vertices are the
squarefree positive integers $d\le e^B$ with every prime factor at
least $e^{A_0}$. We include the vertex $1$. Write $\phi$ for Euler's
totient and put
\[
 \mu_d=1/\phi(d),\qquad
 \delta_d=\sum_{p\mid d}\frac{\log p}{p-1},\qquad
 \lambda_d=\frac{d}{\phi(d)}\delta_d .
\]
Here $p$ denotes a prime. Join $d$ to $dp$ if both are vertices and put
\begin{equation}\label{graphop}
 (Pz)_d=\sum_{p\mid d}(\log p)z_{d/p}
 +\sum_{\substack{A_0\le\log p\le B-\log d\\p\nmid d}}
                         \frac{\log p}{p-1}z_{dp}.
\end{equation}
Then $P$ is self-adjoint for the inner product with weights $\mu_d$,
since $\mu_dP_{d,dp}=\mu_{dp}P_{dp,d}$. Partial summation of the
prime number theorem gives, with an absolute constant $C$,
\begin{equation}\label{mertens}
 \sum_{\log p\le x}\frac{\log p}{p-1}=x+C+o(1)
 \quad(x\to\infty),\qquad P\mathbf1\le(B+O(1))\mathbf1.
\end{equation}
In fact the error in the prime number theorem contributes a convergent
integral, bounded in the tail by a constant times
$\int_{e^x}^\infty dy/(y\log^3 y)$. The row estimate follows by
adding $\log d$ to the upper bound for the second sum in~\eqref{graphop}.

\newpage
\paragraph{Cyclotomic multiplicities.}
Let $s_d$ be the multiplicity of the cyclotomic polynomial $\Phi_d$
in $A$, and put
\[
 q_d=\phi(d)/j,\qquad z_d=\min(1,q_d s_d).
\]
We have $z_1=1$. Write $\Omega_d$ for the set of primitive $d$th
roots of unity. For $s=s_d$, the values $A^{(s)}(\zeta)/s!$
at $\zeta\in\Omega_d$ are all nonzero. Their product has absolute
value at least
\begin{equation}\label{normineq}
 (d e^{-\delta_d})^{s\phi(d)}
 \prod_{p\mid d} p^{\phi(d/p)s_{d/p}}
 \prod_{p:\ dp\ {\rm a\ vertex}}p^{\phi(d)s_{dp}} .
\end{equation}
Indeed, evaluate $(\Phi'_d)^s(A/\Phi_d^s)$ at each $\zeta$.
The product of the absolute values of $\Phi'_d$ is
$(d e^{-\delta_d})^{\phi(d)}$. This follows by differentiating the
M\"obius product for $\Phi_d$ at $\zeta$. For each divisor $b>1$
of $d$, the factor $|\zeta^{d/b}-1|$ has geometric mean
$|\Phi_b(1)|^{1/\phi(b)}$. This is $p^{1/(p-1)}$ for
$b=p$, and $1$ for composite squarefree $b$, by factoring
$(X^b-1)/(X-1)$ at $1$. For $p\nmid d$ the resultant of
$\Phi_d,\Phi_{dp}$ has absolute value $p^{\phi(d)}$.
In fact $\Phi_{dp}(X)=\Phi_d(X^p)/\Phi_d(X)$, so evaluation at the
primitive roots after differentiation gives this value by permutation.
All other nonzero integral resultants have absolute value at least one.

Thus dividing the logarithm of \eqref{normineq} by $j$ yields a
lower bound of $q_ds(\log d-\delta_d)+(Pz)_d$.

\paragraph{The derivative polynomials.}
Write $A(X)=\sum_i c_i X^i$. Take $C_0(X)=1$ and for $s\ge1$ use
the monic Chebyshev polynomial on $[0,n]$,
\[
 C_s(X)=2(n/4)^s T_s(2X/n-1),\qquad T_s(\cos y)=\cos(sy).
\]
Define
\[
 F_s(X)=\frac{\sum_{i=0}^{n-1}c_i C_s(i)X^i}{2n(n/4)^s}.
\]
Each coefficient of $F_s$ has absolute value at most $1/n$.
For $\zeta\in\Omega_d$ and $s=s_d$ all the moments
$\sum_i c_i\zeta^i i^b$, $0\le b<s$, vanish. This follows from
vanishing of the falling factorial moments by differentiation.
Since $C_s$ has the same leading coefficient as that falling
factorial, we get the exact identity
\begin{equation}\label{derivpoly}
 \left|\frac{A^{(s)}(\zeta)}{s!}\right|
   =\frac{2n(n/4)^s}{s!}|F_s(\zeta)|.
\end{equation}
An individual estimate $|F_s(\zeta)|\le1$ loses too much for our
choice of constants. We bound the sum of the squares over all
orders, allowing for the varying derivative index.

\newpage

\paragraph{A joint mean square bound.}
Set $\Omega=\bigcup_d\Omega_d$. Distinct members of $\Omega$ have
arguments, measured in turns modulo one, separated by at least
$e^{-2B}\ge 1/n$. This follows by subtracting two fractions with
denominators at most $e^B$, since $e^{2B}=e^2j^2/r^2\le n$
for large $j$. We use
\begin{equation}\label{largesieve}
 \sum_{\zeta\in\Omega}\left|\sum_{i=0}^{n-1}u_i\zeta^i\right|^2
       \le C_1 n\sum_{i=0}^{n-1}|u_i|^2
\end{equation}
with an absolute $C_1$. Here is an elementary proof. For complex
$b_\zeta$, the nonnegative weights $2n-|k|$ dominate $n$ for
$0\le k<n$, so
\begin{align*}
 n\sum_{k=0}^{n-1}\left|\sum_{\zeta} b_\zeta\zeta^k\right|^2
 &\le \sum_{|k|<2n}(2n-|k|)
                 \left|\sum_\zeta b_\zeta\zeta^k\right|^2\\
 &=\sum_{\zeta,\omega} b_\zeta\overline{b_\omega}
      \left|\sum_{i=0}^{2n-1}(\zeta\bar\omega)^i\right|^2.
\end{align*}
The diagonal kernel is $4n^2$. At circular distance
$y\in(0,1/2]$ the kernel is at most $4/|\zeta-\omega|^2\le1/(4y^2)$.
For each fixed $\zeta$ there are at most two points with distance
in $[h/n,(h+1)/n)$ for each $h\ge1$. Thus each row sum is
$O(n^2)$. Apply $2|b_\zeta b_\omega|\le|b_\zeta|^2+|b_\omega|^2$
and use duality to get \eqref{largesieve}.

For each vertex set
\[
 Z_d=\frac1{(s_d+1)^2}\sum_{\zeta\in\Omega_d}|F_{s_d}(\zeta)|^2.
\]
In particular $Z_d>0$. Grouping by $s_d$, extending the inner
sum to $\Omega$ and applying \eqref{largesieve} gives
\begin{equation}\label{joint}
 \sum_d Z_d\le\sum_{s\ge0}\frac{C_1}{(s+1)^2}\ll 1 .
\end{equation}
The geometric mean of the absolute values of $F_s$ on $\Omega_d$,
for $s=s_d$, is therefore at most $(s+1)\sqrt{Z_d/\phi(d)}$.
The saving $\phi(d)^{-1/2}$ here will matter at the upper end
of the range of $d$. The quantity $Z_d$ will be charged against
\eqref{joint}.

\newpage
\paragraph{A family of local bounds.}
For $0\le q\le1$ put
\[
 Y=\tfrac52(1-q),\qquad b=1-Y=\tfrac52q-\tfrac32,\qquad r'=r e^{-b}.
\]
The coefficient of $z_d$ in the local estimate will be
\[
 M_q=\log\frac{n r'}{4j}=B+a-\eps-5q-Y .
\]
We claim, for every $d>1$ and the same vector $z$, that
\begin{align}
 (Pz)_d\le{}& M_q z_d+\frac{e^b+\eps}{r}
          +(1+\eps)Bq_d+\lambda_d+E_d(q),\label{subharm}\\
 &E_d(q)\ge0,\qquad \sum_{d>1}\mu_d E_d(q)\le\eps/r .\nonumber
\end{align}
All estimates below hold uniformly in $q$. When $z_d=1$ use the
row bound \eqref{mertens}, since $M_q-B\sim r$. Now take
$z_d=q_ds<1$ and write $\phi=\phi(d)$. Put $W=j/(\phi r')$.
As $(n/4)=\phi e^{M_q} W$, the elementary inequality
$W^s/s!\le e^W$ gives
\[
 \frac{(n/4)^s}{s!}\le (\phi e^{M_q})^s e^W .
\]
Compare \eqref{normineq} and \eqref{derivpoly} using the geometric
mean bound above, and take logarithms divided by $j$. Since
$q_dW=1/r'$, $z_d\log(\phi/d)\le0$ and $z_d\delta_d\le\lambda_d$,
this gives
\begin{align*}
 (Pz)_d\le{}&M_qz_d+\frac1{r'}+\lambda_d\\
 &+q_d\left(\log(2n)+\log(s+1)+\tfrac12\log Z_d
                                      -\tfrac12\log\phi\right).
\end{align*}
Since $\phi\le d\le e^B=ej/r\le j$ eventually and $q_ds<1$,
we have $s+1\le2j/\phi$.
Thus the expression in parentheses is at most
\[
 \log(4n/j)+5\log r'+\tfrac32\log\frac j{\phi(d)\,(r')^2}
                              +\tfrac12\log\frac{jZ_d}{(r')^4}.
\]
The first two terms sum to $K+O(r)\le(1+\eps)B$.
For the last two use $\log y\le y$. After multiplication by $q_d$
they cost at most
\[
 \frac{3}{2(r')^2}+\frac{\phi Z_d}{2(r')^4}.
\]
The first term is at most $\eps/r$ eventually. Take the second as
$E_d(q)$. Its $\mu$-weighted sum is $O(r^{-4})$ by \eqref{joint},
which proves \eqref{subharm}. The free parameter $q$ will be varied
during the integration. No differentiation of $E_d(q)$ is required.
We will also use $Y$ as the width of the range near the upper
cutoff where a different estimate replaces \eqref{subharm}.

\newpage
\paragraph{An evolution equation.}
We seek positive weights with which to sum \eqref{subharm}.
Use time $\tau\ge0$, and let
\[
 R_d=B-\log d,\qquad G_\tau(d)=\prod_{p\mid d}(1-p^{-\tau}).
\]
Define
\begin{align*}
 U(\tau)&=\int_0^1(1-y)e^{-B\tau y}\,dy,&
 V(\tau)&=\int_0^1 y e^{-B\tau y}\,dy,\\
 H_\tau(d)&=G_\tau(d)\big(U(\tau)+e^{-R_d\tau}V(\tau)\big).
\end{align*}
Then $H_0=\mathbf1_{\{1\}}$, $0<V\le U$, and whenever $dp$
is a vertex with $p\nmid d$,
\begin{equation}\label{heatcmp}
 H_\tau(dp)\le 2(1-p^{-\tau})H_\tau(d).
\end{equation}
We first compute $(PH_\tau)_d$ with the upward sum replaced by
an integral in the logarithm of the new prime. Write $G=G_\tau(d)$,
$R=R_d$, $E=e^{-R\tau}$ and use primes on functions for time
derivatives. For $\tau>0$, the exact downward sum is
\[
 G'(U+EV)+(B-R)GU .
\]
Indeed $\sum_{p\mid d}(\log p)p^{-\tau}G_\tau(d/p)=G'$ and
$G_\tau(d/p)=G+p^{-\tau}G_\tau(d/p)$. The upward integral is
\begin{align*}
 G\int_0^R(1-e^{-\tau x})(U+e^{-(R-x)\tau}V)\,dx
 =G\left(RU+\frac{1-E}{\tau}(V-U)-REV\right).
\end{align*}
The identities
\[
 U'=(V-U)/\tau,\qquad V'=(U-V)/\tau-BV
\]
follow by integration by parts. Consequently the downward sum
plus the upward integral equals
\[
 \frac{d}{d\tau}H_\tau(d)+B H_\tau(d).
\]
The factor $e^{-R\tau}$ accounts for the available range of new
prime factors, even for vertices close to the upper cutoff.

\paragraph{Replacing the prime sum.}
For $0\le x\le R$ the integrand after removing $G$ is increasing
and bounded by $2U$. Write $\nu$ for the prime measure in \eqref{mertens}.
For large $r$, every subinterval $I$ of $[A_0,R]$ satisfies
$\big|\nu(I)-|I|\big|\le\eps/100$ for either choice of endpoints. This follows by subtracting
the asymptotics, since even the largest atom there tends to zero.
Integration against the increasing integrand therefore costs at
most $2\eps U/5$, by partial summation. The interval below $A_0$
costs at most $2A_0\min(1,A_0\tau)U$. Excluding primes dividing
$d$ costs at most $2\delta_d U$. Using $GU\le H_\tau(d)$ yields
\begin{align}
 H'_\tau(d)&\le(PH_\tau)_d-BH_\tau(d)
                 +(E(\tau)+2\delta_d)H_\tau(d),\label{evolve}\\
 E(\tau)&=2\eps/5+2A_0\min(1,A_0\tau).\nonumber
\end{align}

\paragraph{Average costs for the weights.}
Write $H_d=H_\tau(d)$, $M=\sum_d\mu_d H_d$.
We have $0\le H_d\le1$ and
\begin{equation}\label{loss}
 \sum_d\mu_d H_d \delta_d
 \le\sum_d\mu_d H_d \lambda_d \le \frac{\eps}{r}M.
\end{equation}
To see this, first estimate $\sum_d\mu_d H_d\,d/\phi(d)$ by
expanding
\[
 d/\phi(d)=\prod_{p\mid d}(1+1/(p-1)).
\]
For each term indexed by a divisor $b\mid d$ write $d=bu$.
By \eqref{heatcmp}, $H_{bu}\le 2^{\omega(b)}H_u$, where $\omega$
counts distinct prime factors. This bounds the sum by
\[
 M\prod_{p\ge e^{A_0}}\left(1+\frac{2}{(p-1)^2}\right)\le 2M.
\]
Now expand $\delta_d$ and remove the distinguished prime $p$ from
$d$. Use \eqref{heatcmp} once more and $p/(p-1)\le2$. The second
sum in \eqref{loss} is at most
$8M\sum_{p\ge e^{A_0}}\log p/(p-1)^2=o(M/r)$, since $e^{A_0}=r^8$.
Summing \eqref{evolve} and using self-adjointness, \eqref{mertens}
and \eqref{loss}, we obtain
\begin{equation}\label{mass}
 M'\le \big(O(1)+2A_0+2\eps/r\big)M\le\eps r M,\qquad
 M\le e^{\eps r\tau},
\end{equation}
as $M(0)=1$.

\paragraph{Two estimates near the cutoff.}
Set $s=(1-3\eps)r$ and $q=e^{-s\tau}$ in the local bounds.
As above, $Y=5(1-q)/2$ and $b=1-Y$. Call a vertex low if
$\log d\le B-Y$ and high otherwise. For the low vertices we need
\begin{equation}\label{toll}
 \sum_{\rm low}\mu_d H_d Bq_d
 \le
 \begin{cases}
  (1+10\eps)e^bM/r&(\tau\ge r^{-2}),\\
  30 M/r&(\tau>0).
 \end{cases}
\end{equation}
In \eqref{heatcmp} we can use $H_{dp}\le f H_d$ with $f=2$
always and $f=1+\eps/100$ when $\tau\ge r^{-2}$.
Indeed, with $x=B\tau$,
\[
 U=\frac{x-1+e^{-x}}{x^2},\quad
 V=\frac{1-(1+x)e^{-x}}{x^2},\quad
 \frac{V}{U}\le\frac1{x-1}\quad(x>1),
\]
and $B/r^2\to\infty$. Put $B'=B-Y$. Removing one prime factor gives
\begin{align*}
 \sum_{\rm low} H_d\log d
 &\le f\sum_u H_u
              \sum_{A_0\le\log p\le B'-\log u}\log p\\
 &\le f(1+\eps)e^{B'}\sum_u H_u/u
 \le f(1+\eps)e^{B'} M.
\end{align*}
The inner sum is empty or its upper endpoint in the prime variable
is at least $e^{A_0}$, so the prime number theorem applies uniformly.
Also $B'\le\log d+\log(1/\eps)+\eps e^{B'}/d$ by $\log y\le y$.
It follows that
\[
 (B'-\log(1/\eps))\sum_{\rm low} H_d
 \le\big(f(1+\eps)+\eps\big)e^{B'} M .
\]
Multiplying by $B/j$ and using $e^{B'}=je^b/r$ proves
\eqref{toll}, since $B/(B'-\log(1/\eps))\le1+\eps$ eventually
and $\mu_d q_d=1/j$.

Put $Z=\sum_d\mu_d H_d z_d$. For high vertices we instead prove
\begin{equation}\label{upperband}
 \sum_{\rm high}\mu_d H_d(Pz)_d\le(Y+\eps/2)Z .
\end{equation}
Indeed $B-\log d<Y\le5/2<A_0$, so there are no upward edges
out of this range. Reverse the downward edges by writing $d=up$.
The left side of \eqref{upperband} is at most
\[
 f\sum_u\mu_u H_u z_u
 \sum_{\substack{B'-\log u<\log p\le B-\log u\\
                             \log p\ge A_0}}\frac{\log p}{p-1}.
\]
The inner sum is at most $Y+\eps/100$ by \eqref{mertens},
uniformly in $u$ and $\tau$. For $\tau\ge r^{-2}$ use
$f=1+\eps/100$. For smaller $\tau$ use $f=2$ and
$Y\le 5s\tau/2\le5/(2r)$. In both cases the product is bounded
by $Y+\eps/2$ eventually. This proves \eqref{upperband}.
The set of high vertices changes with $\tau$, but we only use this
partition to estimate a finite sum at that time.

\paragraph{A differential inequality at the root.}
Set $G_*=K-(Pz)_1$. If $G_*<0$ the desired lower bound on
$(Pz)_1$ already holds. Suppose $G_*\ge0$. Since $M_q\ge K$
eventually, at the root we can use $(Pz)_1+G_*\le M_qz_1$.
For the other low vertices use \eqref{subharm}, and bound the
high contribution by \eqref{upperband}. The total coefficient of
$Z$ is at most
\[
 M_q+Y+\eps/2=B+a-\eps/2-5q ,
\]
where we have extended the nonnegative term $M_q z_d$ to every
vertex. The low contribution \eqref{toll} now has the same factor
$e^b$ as the local bound \eqref{subharm}. This is why we chose
the splitting point $B-Y$.

Multiply \eqref{evolve} by $\mu_d z_d$, sum and move $P$ onto $z$.
We get
\begin{align}
 Z'+G_* H_1
 &\le (a-5q)Z+\mathcal E(\tau),\label{rootdiff}\\
 \mathcal E(\tau)
 &=\left(\frac{110\eps+2\exp(\tfrac52q-\tfrac32)}r
           +\frac{120}r e^{-r^2\tau}\right)e^{2\eps r\tau}.\nonumber
\end{align}
Here are details of the errors. Use $\delta=\eps/2$ in place of
$\eps$ throughout \eqref{evolve}--\eqref{mass}.
Since $4A_0^4\le\delta^4r$ eventually,
\[
 E(\tau)-\delta\le\frac{2A_0^4\tau^2}{\delta}
 \le\frac{\delta}{r}e^{\delta r\tau}.
\]
The first step follows from
$2A_0^2\tau\le\delta/2+2A_0^4\tau^2/\delta$, and the second uses
$e^y\ge y^2/2$ for $y\ge0$. By \eqref{mass} and $Z\le M$,
$(E(\tau)-\delta)_+Z\le(\delta/r)e^{2\delta r\tau}$.
The $\lambda_d$ and $2\delta_d$ terms cost at most
$3\delta M/r$ by \eqref{loss}. The $E_d(q)$ terms cost at most
$\eps/r$ since $H_d\le1$. For the low vertices use \eqref{toll}
multiplied by $1+\eps$. For $\tau\ge r^{-2}$ we have
$(1+\eps)(1+10\eps)e^b\le e^b+36\eps$. For $\tau<r^{-2}$ the
coarser bound is absorbed by $120e^{-r^2\tau}$, since
$e^{-1}>1/3$. These estimates give \eqref{rootdiff}.

\paragraph{The gain from varying $q$.}
Put
\[
 m(\tau)=1+\frac{5}{r}(1-q),\qquad
 D(\tau)=\frac{(1-e^{-B\tau})^2}{B\tau}.
\]
Then $m'\le5qm$ and $m\le1+\eps$ for large $r$. Directly from
the formulas for $U,V$, we have $D'=B(H_1-D)$ and $D(0+)=0$.
Consider
\[
 X(\tau)=m(\tau)e^{-a\tau}\left(Z+\frac{G_*}{B}D(\tau)\right).
\]
We have $X\ge0$ and $X(0+)=1$. Combining \eqref{rootdiff} with
the derivative of $D$ gives
\[
 X'\le -\frac{G_*}{B}m(\tau)e^{-a\tau}
                 \frac{(1-e^{-B\tau})^2}{\tau}
        +m(\tau)e^{-a\tau}\mathcal E(\tau).
\]
To see the sign, divide by $me^{-a\tau}$ and note that
$(m'/m-5q)Z+(m'/m-a)(G_*/B)D\le0$ since $a\ge5$.
The integral of the error is at most
\begin{align}
 &(1+\eps)\left(
 \frac{110\eps+(4/5)(e-e^{-3/2})}{rs}+\frac{120}{r^3}\right)
 \le \frac{1.999}{r^2} .\label{charge}
\end{align}
Indeed $e^{-a\tau+2\eps r\tau}\le e^{-s\tau}=q$.
In the term involving $\exp(5q/2-3/2)$, change variables from
$\tau$ to $q$. The resulting integral is
$2\int_0^1 e^{5q/2-3/2}\,dq=(4/5)(e-e^{-3/2})$.
The last inequality uses $\eps\le10^{-5}$, $e<2.718282$,
$e^{-3/2}>2/9$ and sufficiently large $r$.

For $y>0$, Frullani's integral gives
\[
 J(y)=\int_0^\infty e^{-y\tau}\frac{(1-e^{-B\tau})^2}{\tau}\,d\tau
      =\log\frac{(y+B)^2}{y(y+2B)} .
\]
For example, integrate $(e^{-u\tau}-e^{-v\tau})/\tau$ for
$0<u<v$ by writing it as $\int_u^v e^{-z\tau}\,dz$.
In particular $J(a)\ge\log B-\log a-\ell$, and
\begin{align*}
 J(a)-J(a+s)
 &\ge \log(1+s/a)-2s/(a+B)\\
 &\ge 0.692
\end{align*}
eventually, since $s=(1-3\eps)r$ and $a\le(1+\eps)r$.
Consequently
\begin{align}
 \int_0^\infty m(\tau)e^{-a\tau}\frac{(1-e^{-B\tau})^2}{\tau}\,d\tau
 &=J(a)+\frac{5}{r}\big(J(a)-J(a+s)\big)\nonumber\\
 &\ge\log B-\log a-\ell+\frac{3.46}{r}.\label{green}
\end{align}
Integrating the differential inequality for $X$ over finite intervals
and using nonnegativity at the upper endpoint now gives
\begin{equation}\label{energy}
 \frac{G_*}{B}\left(\log B-\log a-\ell+\frac{3.46}{r}\right)
          \le 1+\frac{1.999}{r^2}.
\end{equation}
This step explains the choice of the varying parameter. It produces
a positive multiple of $J(a)-J(a+s)$ while the exponential in
\eqref{subharm} is averaged over $0\le q\le1$ in \eqref{charge}.

\paragraph{From the root back to an integer.}
As $\log B\ge r-0.001/r$ for large $j$, the positive denominator
$D_1=r-\log a-\ell+1.46/r$ satisfies
\[
 (1+1.999/r^2)D_1
 \le\log B-\log a-\ell+3.46/r
\]
by $D_1\le r$, since $1.46/r\le\ell$ eventually and $a>1$. Hence \eqref{energy} and $B\le K$ imply
\[
 (Pz)_1\ge K-K/D_1 .
\]
Finally $a_j(A)=(A/(X-1)^j)(1)$ is a nonzero integer.
Dividing out the cyclotomic factors first shows that it is divisible
by $\prod_{A_0\le\log p\le B}p^{s_p}$, since $\Phi_p(1)=p$.
As $z_p\le(p-1)s_p/j$, it follows that
\[
 \log|a_j(A)|\ge\sum_{A_0\le\log p\le B}s_p\log p
 \ge j(Pz)_1 \ge jK-\frac{jK}{D_1}.
\]
This proves Lemma~\ref{spacing}.\hfill$\square$

\section{Counting the moment vectors}\label{moments}
Return to $t,L,u,v,w$ evaluated at a large positive integer $N$.
Let $n,m$ be any two integer sequences satisfying
\[
 n\sim 2L/\ell,\qquad m\sim 2\sqrt{Lv/u}.
\]
For each vector $e=(e_i)_{0\le i<n}$ with $e_i\in\{-1,1\}$,
form its moment vector
\[
 \left(\sum_{\substack{0\le i<n\\e_i=1}}\binom ij\right)_{0\le j<m}.
\]
The error bounds below may depend on these sequences and are uniform
in the indicated indices and prefixes. Let $\mathcal N(n,m)$ be the number of distinct such vectors and put
\begin{equation}\label{momentden}
 \xi=\log(8\ell)-254/100,\qquad
 D=v-w-2\ell+\frac{\xi-w}{v}.
\end{equation}
We claim
\begin{equation}\label{groups}
 \log\mathcal N(n,m)\le\frac{m^2u}{4\big(D+o(1/v)\big)} .
\end{equation}

For each $j$, entry $j$ ranges between $0$ and $\binom n{j+1}$.
The crude total logarithmic cost for $j<m/v^2$ is
$O(m^2 u/v^4)$. Fix now $m/v^2\le j<m$ and condition on a common
prefix of length $j$. If the next entries of $e,e'$ differ, put
\[
 A(X)=\tfrac12\sum_{i=0}^{n-1}(e_i-e'_i)X^i.
\]
Then $a_j(A)$ is their difference and the vanishing order at $1$
is exactly $j$. For $x_j=\log(m/j)$, uniformly in this range,
\begin{align*}
 K&=u/2+O(v),& r&=v-\ell+O(v/u),\\
 \eta&=v-w-\log(2\ell)+2x_j+o(1),&
 0&\le x_j\le 2w .
\end{align*}
In particular $K/r^2\le n/j^2\le Kr^6$ for all sufficiently large $N$.
Here $a_0=v+w-\log(8\ell)+3+2x_j+o(1)$. Expanding the
denominator in Lemma~\ref{spacing} gives
\begin{align*}
 r-\log a_0-\ell+(146/100+o(1))/r
 =D+\frac{1-2x_j+o(1)}v .
\end{align*}

The number of choices after any given prefix is at most one plus
the range divided by the minimum spacing. We use
$\log(1+e^y)\le\ell+\max(0,y)$. Since
$\log\binom n{j+1}\le j\log j+O(jv)$, the logarithm of this
branching number is at most
\[
 \frac{ju}{2}\left(\frac1D-
        \frac{1-2x_j}{vD^2}+o(v^{-3})\right)+O(jv).
\]
The quadratic remainder in the reciprocal is $O(w^2/v^5)$
uniformly, since $|1-2x_j|=O(w)$.
Furthermore $\sum_{j=1}^{m-1}j\sim m^2/2$ and
\[
 \frac{2}{m^2}\sum_{m/v^2\le j<m} j x_j
       \longrightarrow 2\int_0^1 y\log(1/y)\,dy=\tfrac12 .
\]
Thus the term $1-2x_j$ has weighted mean $o(1)$. The errors from
the small $j$ and the $O(jv)$ terms are $o(m^2u/v^3)$. Using
$\sum_{j=1}^{m-1}j=m^2/2+O(m)$ proves \eqref{groups}.

\paragraph{Choosing the parameters.}
Fix a small constant $\delta>0$, to be chosen in Section~\ref{inverse}. For the remainder take
\begin{align}
 n&=\floor{\frac{2L}{\ell}(1+v^{-3})},&
 m&=\floor{2\sqrt{L(D-\delta/v)/u}},\label{nm}\\
 T&=\ell t\sqrt{\frac{D-\delta/v}{Lu}}\,(1-4v^{-3}),&
 Q&=\floor{N e^{-T}},\qquad h=\ceil{2N/Q}.\label{TQ}
\end{align}
By \eqref{groups}, $\log\mathcal N(n,m)\le L(1-\delta/(2v^2))$
eventually. There is therefore a class $\F$ with
\begin{equation}\label{signsize}
 t^{1+2/v^3}\le |\F|\le t^3 .
\end{equation}
For $0\le r<m$ the quantity $\sum_{e_i=1}i^r$ is independent of
$e\in\F$, as the binomial polynomials form a basis over the rationals.

\paragraph{Why the precision matters.}
The exponent $2/v^3$ tends to zero, but multiplying it by $\log t=L$
still gives much more than $\log L$. This is enough to remove all the
large moduli at a total cost negligible even on the scale $g(N)/v^2$.

\section{Projections from complementary products}\label{proj}
\begin{lem}\label{graph}
With \eqref{nm}--\eqref{TQ}, there are an integer $M<Q$, a nonempty
set $\A\subseteq[0,M)\cap\Z$ and a map $f:\A\to[0,M)\cap\Z$
such that for all integers $0\le j\le h$ simultaneously
\[
 \left|\{f(a)+ja:a\in\A\}\right|\le|\A|\,t^{-1-1/v^3}.
\]
\end{lem}
\begin{proof}
Put $\sigma=v^{-3}$.
Set $\Delta=n!$, $B=\ceil{h^{(1+\sigma)/m}}$, and form
\[
 b_i=\Delta(B+i)+1,\qquad R=\prod_{0\le i<n}b_i,\qquad
 P_e=\prod_{e_i=1}b_i,\quad W_e=\prod_{e_i=-1}b_i .
\]
Thus $P_eW_e=R$. The $b_i$ are pairwise coprime. Any prime
dividing both $b_i$ and $b_l$ for $i\ne l$ would divide
$\Delta(i-l)$ and hence $\Delta$, which is impossible.
Consequently $\gcd(P_e,W_e)=1$ and the $P_e$ are distinct.

\paragraph{Their short ranges.}
Let $U=B+1/\Delta$. The expansion
\[
 \log b_i=\log(\Delta U)
 +\sum_{r=1}^{m-1}\frac{(-1)^{r-1}}r\left(\frac iU\right)^r
 +O\big((n/B)^m\big)
\]
holds uniformly, since $n/B=o(1)$. All $e$ have the same number
of plus signs. Summing over $i$ with $e_i=1$ and subtracting the
formula for $e'$ gives
\[
 |\log(P_e/P_{e'})|\ll n(n/B)^m\le h^{-1-\sigma/2} .
\]
Here $(m+1)\log n=o(\sigma\log h)$ and $B^m\ge h^{1+\sigma}$.
The same estimate holds for the complementary products.

Exchange the two factors throughout if necessary so that
$p=\min_{e\in\F} P_e\le w_*=\min_{e\in\F} W_e$.
Put $D_*=h(\max_{e\in\F}P_e-p)$. As $|\F|\ge2$ we have $D_*\ge1$, and
\begin{equation}\label{thin}
 D_*/p\ll h^{-\sigma/2},\qquad
 h(W_e-w_*)\le w_*,\qquad |\F|D_*/p=o(1).
\end{equation}
In particular the first coordinate below can be much shorter
than $p$. This leaves room to separate the horizontal values.

\paragraph{Projections on a hyperbola.}
Choose an integer $0\le\tau<p$. For $e\in\F$ and integers
$0\le x<D_*$, $0\le y<w_*$ put
\[
 G=W_e x+P_e(y+\tau),\qquad F=x(y+\tau).
\]
For every integer $0\le j\le h$,
\begin{equation}\label{collapse}
 F+jG=(x+jP_e)(y+\tau+jW_e)-j^2R .
\end{equation}
The two factors range over at most $2D_*$ and $2w_*$ consecutive
integers respectively, by \eqref{thin}. Hence $F+jG$ has at most
$4D_*w_*$ possible values for each slope. Moreover $0\le F,G<4R$
since $x<P_e$ and $y,\tau<W_e$.

\paragraph{Making the horizontal coordinate injective.}
For a fixed $e$, equality of two $G$ values first gives $x=x'$
by reduction modulo $P_e$, then $y=y'$. Now fix $(e,x,y)$
and $e'\ne e$. A collision with some $(e',x',y')$ requires
\[
 W_{e'}x'\equiv W_e x+P_e y+P_e\tau\pmod{P_{e'}} .
\]
Take $d=\gcd(P_e,P_{e'})\le |P_e-P_{e'}|\le D_*$.
Modulo $d$ the congruence fixes $x'$ in one class, giving at most
$1+D_*/d$ choices. Each fixes $\tau$ in one class modulo $P_{e'}/d$
if soluble, hence in at most $d$ ways since $p\le P_{e'}$. There
are at most $2D_*$ bad parameters per competing sign vector.
A uniform choice of $\tau$ therefore loses an expected proportion at
most $2|\F|D_*/p=o(1)$ of inputs upon deleting all collisions.

For a choice attaining this bound, take $\A$ to be the remaining
$G$ values and put $f(G)=F$. We have $|\A|\ge(1-o(1))|\F|D_*w_*$.
The projection ratio is at most $(4+o(1))/|\F|$. By
\eqref{signsize} this suffices. Finally $M=4R$ satisfies
\begin{align*}
 \log M&=n\big(\log B+O(n\log n)\big)\\
 &=t(1+v^{-3})^2(1-4v^{-3})+o(t/v^3)\\
 &< t-t/v^3 <\log Q.
\end{align*}
Here $\log h=T+O(1)$, $n^2\log n=o(t/v^3)$, and the relative
errors from the floors in \eqref{nm} are $o(v^{-3})$.
\end{proof}

\section{One omitted class for every large modulus}\label{large}
The next step converts the small projections into overlapping
arithmetic progressions. The overlap is measured on an interval.
In particular the sparse set $\A$ need not itself contain many
primes. Related projection and progression questions appear in
Green and Ruzsa~\cite{GR}.

\begin{lem}\label{cleanup}
For $T,Q,h$ as in \eqref{TQ}, from
any nonempty $\mathcal S\subseteq[1,N]\cap\Z$ one can delete at most
$t^{-1/(2v^3)}|\mathcal S|$ points to miss a class modulo every
integer $p>Q$.
\end{lem}
\begin{proof}
First work on $[1,2N]$. Let $\mathcal M$ be the set of untreated
integers $p$ in $(Q,N]$, including composites. Write $a=|\A|$,
$H_N=\sum_{w=1}^N 1/w\le 2t$ and $Z=\sum_{p\in\mathcal M}1/p$.
While $Z\ge t^{-2}$, set
\[
 z_w=\sum_{\substack{p\in\mathcal M\\p-w\in\A}}\frac1p,\qquad
 1\le w\le N.
\]
Each $p$ contributes for exactly $a$ shifts, since $0\le x<M<Q<p$
for all $x\in\A$. Thus $\sum_w z_w=aZ$ and some $w$ satisfies
$wz_w\ge aZ/H_N$. Treat all $p$ counted in this $z_w$ at once,
choosing the class $f(p-w)\bmod p$. Each hit has the form
\[
 f(x)+jp=jw+(f(x)+jx),\qquad x=p-w,\quad
 0\le j\le\min(h,2N/w).
\]
Here $f(x)<p$ and $p\ge w$. By Lemma~\ref{graph} the number
of distinct hits in this step is at most
\[
 (4N/w)at^{-1-1/v^3}\le 4NH_N t^{-1-1/v^3} z_w/Z .
\]
Remove these moduli from $\mathcal M$. Its weight drops to $Z-z_w$.
Writing $\delta_0=t^{-2}$, we have
\[
 z_w/Z\le 2\big(\log(\delta_0+Z)-\log(\delta_0+Z-z_w)\big)
\]
by integration, since $\delta_0\le Z$. These differences telescope
to $O(L)$. Each step treats at least one modulus. At termination
choose zero for each remaining modulus, with at most $2N\delta_0$
further hits in all.

The combined union $E\subseteq[1,2N]$ has
size $O(N(Lt^{-1/v^3}+t^{-2}))$. Translate every chosen class
by $-z$ for one common uniform integer $0\le z<N$. Each point
of $\mathcal S$ now has probability at most $|E|/N$ of removal,
because its translate lies in $[1,2N]$. Some choice therefore loses
at most the claimed fraction, since $v^3\log L=o(L)$. For $p>N$ a class is missing automatically.
\end{proof}

\section{Smooth multipliers}\label{smooth}
Follow the smooth multiplier strategy in~\cite{Yu}, keeping the
dependence on the cutoff. Set
\[
 \eps=T/t,\qquad U=\log(1/\eps),\qquad V=\log U,\qquad
 \Phi(z)=\int_0^z\frac{e^y-1}{y}\,dy .
\]
From \eqref{TQ}, $U=u/2+O(v)$ and $V=v-\ell+O(v/u)$.
Define
\begin{equation}\label{saddle}
 Y=\frac{TV}{U+\Phi(V)+3V},\qquad
 y_0=\floor{e^Y},\qquad D_0=\floor{e^{T-3L}}.
\end{equation}
Here $Y\sim TV/U$. More precisely, two integrations by parts on
$[V/2,V]$ give
\[
 \Phi(V)=\frac{U}{V}\big(1+1/V+O(V^{-2})\big),\qquad
 \frac{UY}{T}=V-1+O(V^{-2}).
\]
For $p\le y_0$ omit a uniformly random nonzero class independently
at each prime. For $y_0<p\le Q$ omit zero. Count only integers
\[
 dq\le N,\qquad q>Q\ \text{prime},\qquad d\le D_0,\quad
              d\ \text{with all prime factors at most } y_0 .
\]
The representations are unique since $Q>\sqrt N$.
Each candidate survives with probability
\[
 w(d)=\prod_{\substack{p\le y_0\\p\nmid d}}
          \left(1-\frac1{p-1}\right),
\]
where the product is over primes. In fact at $p\mid d$ the candidate
is automatically allowed, and at all other small primes it is nonzero.

On the set of \emph{all} positive integers supported on primes
$p\le y_0$, give $d$ mass $w(d)/d$. This is a probability law.
Independently for each $p$ the exponent equals $i\ge1$ with probability
$p^{-i}$ and equals zero with the remaining probability.
For $Z=\log d$ this gives
\begin{equation}\label{mean}
 \E Z=\sum_{p\le y_0}\frac{p\log p}{(p-1)^2}=Y+O(1),
 \qquad \E Z^2\ll Y^2
\end{equation}
by Mertens' estimate $\sum_{p\le y}\log p/p=\log y+O(1)$.

Indeed each exponent has second moment $\sum_{i\ge1}i^2p^{-i}\ll1/p$,
and $\sum_{p\le y_0}(\log p)^2/p\ll Y^2$ bounds the variance
up to a constant factor.

\paragraph{Truncating the multiplier.}
Choose $s=V/Y$, so that $s\sim U/T$ and eventually $0<s<1/4$.
Summing a geometric series at each prime gives
\[
 \log\E e^{sZ}\le\sum_{p\le y_0}
      \frac{p^s-1}{(p-1)(1-p^{s-1})}
 \le\Phi(V)+o(1).
\]
Changing the denominator to $p$ costs $O(s)$ because
$\sum_p(\log p)p^{2s-2}\ll1$. For the resulting sum use
$\sum_{\log p\le x}(\log p)/p=x+O(1)$ and partial summation with
the increasing weight $(e^{sx}-1)/x$ up to $x=Y$. The main term
is $\Phi(sY)$ and the error is $O(e^{sY}/Y)=o(1)$.
By \eqref{saddle}, $s(T-3L)=U+\Phi(V)+3V+o(1)$. Hence
\begin{equation}\label{tail}
 \Prob(d>D_0)\le(1+o(1))\eps U^{-3}
                    =o\big(g(N)/v^2\big).
\end{equation}
By \eqref{mean} and Cauchy--Schwarz the lost first moment is
$o(Y/v^2)$.

\paragraph{Counting surviving candidates.}
Let $S$ denote their number. The prime number theorem gives,
uniformly for $d\le D_0$,
\[
 \pi(N/d)\ge\frac{N}{td}
       \left(1+\frac{\log d}t-O(1/t)\right)
\]
since $\log(N/d)\sim t$ and $1/(1-z)\ge1+z$ for $0\le z<1$. The lower endpoint costs at most
$D_0 Q\le N/t^3$. Using \eqref{mean} and \eqref{tail} gives
\begin{align*}
 \E S
 &=\sum_{d\le D_0}w(d)\big(\pi(N/d)-\pi(Q)\big)\\
 &\ge\frac Nt\left(1+\frac Yt+o\big(g(N)/v^2\big)\right)
\end{align*}
where $d$ is restricted to the indicated prime support.
Take a realization attaining at least this mean. The relative loss in
Lemma~\ref{cleanup} is at most $t^{-1/(2v^3)}=o(g(N)/v^2)$.
Thus
\begin{equation}\label{gain}
 \R(N)-\pi(N)\ge\frac Nt
             \left(\frac Yt+o\big(g(N)/v^2\big)\right).
\end{equation}

\newpage
\section{The coefficient and the inverse problem}\label{inverse}
\begin{proof}[Conclusion of Theorem~\ref{main}]
Combining \eqref{TQ} and \eqref{saddle} we get
\begin{align*}
 \frac{Y}{2\ell t g(N)}
 &=\sqrt{\frac{D-\delta/v}{v}}\,(1-4v^{-3})
       \frac{u}{2U}\frac{V-1+O(V^{-2})}{v}\\
 &=\left(1-\frac{w+2\ell}{2v}+\frac{\xi-w-\delta}{2v^2}
                -\frac{(w+2\ell)^2}{8v^2}+o(v^{-2})\right)\\
 &\hspace{28mm}{}\cdot\left(1-\frac{1+\ell}v+o(v^{-2})\right)\\
 &=1-\frac{w+2+4\ell}{2v}
       +\frac{\chi_*-\delta/2-w^2/8}{v^2}+o(v^{-2}).
\end{align*}
In particular the terms linear in $w$ at order $v^{-2}$ cancel.
The replacement of $u/(2U)$ by $1$ costs $O(v/u)=o(v^{-2})$.

Fix $c<c'<\chi_*$ and choose $\delta>0$ with $c'<\chi_*-\delta/2$.
By \eqref{gain} this proves the density assertion with $c'$ in
place of $c$ at all sufficiently large integers. For real arguments
take $N=\floor{x}$. Both counting functions are unchanged. Replacing
$N$ by $x$ in the normalizing factor and coefficient has relative
cost $O(1/N)=o(v^{-2})$ by differentiation, so the asserted estimate follows with $c$.

For integers $k$ put $N=\floor{k\log k(1-b_c(k)g(k))}$. In the
remaining equations $v=\log_4 k$. Since $\log N=\log k+O(\log_2 k)$,
we have $\log_2 N-\log_2 k=O(\log_2 k/\log k)$. Hence
\[
 \frac{g(N)}{g(k)}=1+o(v^{-2}),\quad
 b_{c'}(N)=b_{c'}(k)+o(v^{-2}),\quad
 \frac{\log_2 k}{\log k}+g(k)^2=o(g(k)/v^2).
\]
The integer density bound and $\pi(N)=N/\log N+O(N/\log^2 N)$ give
\[
 \R(N)\ge k\left(1+
       \big(2\ell(c'-c)+o(1)\big)\frac{g(k)}{v^2}\right)>k.
\]
Selecting $k$ points yields $H(k)\le N-1$, as required.
\end{proof}
A minimum exists by well-ordering. After translation its endpoints
are $0,H(k)$. Reflection about $H(k)/2$ preserves admissibility and
replaces the mean $\mu$ by $H(k)-\mu$. We may thus take the mean
to be at most $H(k)/2$.

\paragraph{The second correction.}
The shift of $3$ in $a_0$ in Lemma~\ref{spacing} and the gain
of $1.46/r$ in its denominator produce a net loss of $1.54$. The weighted average of
$2\log(m/j)$ in Section~\ref{moments} contributes one more unit,
giving the $2.54$ in \eqref{momentden}. The term $-1$ in $UY/T$
comes from the upper tail of the smooth multiplier. Both the
multiplicities and this tail contribute to the constant
$\chi_*$. For two allowed constants $c_1<c_2$, the difference of
the guaranteed relative savings is exactly
\[
  (b_{c_2}(k)-b_{c_1}(k))g(k)
       = 2\ell(c_2-c_1)\,\frac{g(k)}{v^2}.
\]
Here $v=\log_4 k$, as in the inverse calculation above. The proof
uses a fixed positive difference to pay for the changes of argument
and for the remaining errors.

\newpage
\section*{Formal statements and reproducibility}
In the companion Lean~4 archive, the theorem
\texttt{GR.Moments.Lift.shell\_both} proves both bounds in
Theorem~\ref{main} for the full range of $c$. Its diameter statement
includes the minimizer and the mean condition. The theorem
\texttt{shell\_minimizer} specializes the diameter result to the
rational number $519837/10^6$. The limit and eventual order
properties in \eqref{profile} are proved separately. The project
also bounds $\chi_* - 230/1000$ between $289837/10^6$ and $289839/10^6$.

The formal argument works with inequalities containing arbitrary
positive margins. It uses binomial coefficients for the moment
coordinates and prime sets for vertices of \eqref{graphop}.
It bounds the fraction deleted in the large-modulus step by $L^{-3}$,
which suffices since $L^{-3}=o(g/v^2)$. In the proof of
\eqref{energy} it adds the tail integral of a majorant from
\eqref{charge} to $X$, making the derivative estimate directly
integrable. The statements checked in the archive concern the
conclusions specified there. The exposition here gives separate
derivations of several intermediate estimates.

The following files give entry points for the main parts of the proof.
Names refer to modules under \texttt{GR} in the archive.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\hline
Argument & Module\\
\hline
Joint derivative bound \eqref{joint} & \texttt{RateCycSieve}\\
Time-dependent local estimate \eqref{subharm} & \texttt{RateSharpShell}\\
Root inequality \eqref{energy} & \texttt{ExactWaveShellRoot}\\
Moment count and omitted classes & \texttt{RateCountShell}, \texttt{RateCompletionShell}\\
Smooth multipliers and inversion & \texttt{RateSieveFine}, \texttt{RateFromWave}\\
Two main bounds and coefficient limit & \texttt{RateShellResult}, \texttt{RateProfile}\\
\hline
\end{tabular}
\end{center}

The archive provides sources, pinned dependencies, expanded
statements and instructions for checking the proofs. It uses Lean
4.36.0, Mathlib and the Prime Number Theorem and More project~\cite{PNT}.

\paragraph{Acknowledgements and disclosure.}
We thank the contributors to Lean, Mathlib, LeanArchitect, Leck
and the Prime Number Theorem and More project.
AI systems developed the mathematical arguments, formalized the
results, drafted the paper and performed internal checks under the
author's direction. This preprint has not undergone external peer
review.

\end{document}